\documentclass[12pt,a4paper,leqno]{amsart}
\usepackage[left=25mm,right=25mm,top=35mm,bottom=38mm]{geometry}
\usepackage[OT1]{fontenc}

\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage[bookmarksnumbered=true,pdfauthor={Runhong Zong},
  pdftitle={Volumes of divisorial valuations and singularities of inseparable covers}]{hyperref}
\usepackage{bookmark}

\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cS}{\mathcal S}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fm}{\mathfrak m}
\newcommand{\dd}{\mathrm d}
\newcommand{\Om}{\Omega^1}
\newcommand{\len}{\ell}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\codim}{codim}

\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Hom}{Hom}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[1]

\makeatletter
\def\ps@references{%
  \let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@evenhead{\normalfont\scriptsize\thepage\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\thepage}}
\makeatother

\title[Volumes of divisorial valuations and inseparable covers]
{Volumes of divisorial valuations and\\ singularities of inseparable covers}

\author[Wanmin Yan]{Wanmin Yan}
\address{Wanmin Yan, School of Mathematics, Nanjing University,
 No.\,22 Hankou Road, Nanjing, Jiangsu, China, 210093}
\email{wanminyan@smail.nju.edu.cn}

\author[Runhong Zong]{Runhong Zong}
\address{Runhong Zong, School of Mathematics, Nanjing University,
204 Xinren Building, No.\,22 Hankou Road, Nanjing, Jiangsu, China, 210093}
\email{rzong@nju.edu.cn}
\date{December 12, 2026}
\keywords{Divisorial valuation, volume, log discrepancy,
purely inseparable cover, Tjurina number, Grassmannian}

\begin{document}
\begin{abstract}
Let $v=\ord_E$ be a divisorial valuation centered at a smooth closed point.
The elementary divisors of the pullback of differentials, measured in
the logarithmic cotangent sheaf along the divisor of $v$, have exponents
$c_1,\ldots,c_n$ whose sum is the log discrepancy. We prove that
$\vol(v)\ge 1/(c_1\cdots c_n)$ in arbitrary characteristic. Equality
holds for monomial valuations. We give two proofs, one by interpolation
on spaces of jets and the other by inversion of adjunction on regular
surfaces.

In characteristic $p>0$ we apply the inequality to an isolated
singularity of a purely inseparable cover $w^p=F$ of a smooth
$n$-fold. If the cover is not klt, its Tjurina number is strictly
greater than $(np/(p-1))^n$. It follows that every degree $p$ cover of
$\Gr(r,p)$ obtained by taking the $p$-th root of a smooth
anticanonical divisor has canonical singularities for
$2\le r\le p-2$. The critical points of the defining section may be
degenerate.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $x_1,\ldots,x_n$ be regular parameters at a smooth closed point
$P$ of a variety $X$. For the monomial valuation $v$ with positive
integral weights $a_1,\ldots,a_n$ one has
\[
 A_X(v)=a_1+\cdots+a_n,\qquad
 \vol(v)=\frac{1}{a_1\cdots a_n}.
\]
The first equality is a Jacobian calculation. The second follows by
counting the monomials of weight less than $m$ and letting $m$ tend to
infinity. For an arbitrary divisorial valuation, the Jacobian still
computes the log discrepancy. We ask how much of the second equality
can be recovered from the same Jacobian matrix.

\subsection{Volumes and logarithmic differentials}\label{ss:intro-vol}
Let $k$ be an algebraically closed field of arbitrary characteristic.
Write $v=\ord_E$ for a prime divisor on a normal birational model
$\pi:Y\to X$, with center $P$ on $X$. We work near the generic point
of $E$, where both $Y$ and $E$ are smooth. Let $z$ be a local equation
of $E$. Over the discrete valuation ring $\cO_{Y,E}$ the map
\begin{equation}\label{eq:log-map}
 \pi^*\Om_{X/k}\longrightarrow\Om_{Y/k}(\log E)
\end{equation}
has elementary divisors $z^{c_1},\ldots,z^{c_n}$, ordered so that
$c_1\le\cdots\le c_n$. Each $c_i$ is positive, and the order of the
determinant is $A_X(v)=\sum_i c_i$. For a monomial valuation the $c_i$
are precisely the weights, up to order.

Put $R=\cO_{X,P}$ and $\fa_m(v)=\{f\in R\mid v(f)\ge m\}$. We use
the convention
\[
 \vol(v)=\limsup_{m\to\infty}
       \frac{n!}{m^n}\len_R(R/\fa_m(v)).
\]

\begin{theorem}\label{thm:volume}
Let $P$ be a smooth closed point of an $n$-dimensional variety
over $k$. For every $v=\ord_E$ centered at $P$ and every positive
integer $m$ one has
\begin{equation}\label{eq:main-vol}
 \len_R(R/\fa_m(v))\ \ge\ \frac{m^n}{n!\,c_1\cdots c_n},
 \qquad
 \vol(v)\ \ge\ \frac{1}{c_1\cdots c_n}.
\end{equation}
The volume bound is sharp.
\end{theorem}

By the arithmetic-geometric mean inequality one recovers
$A_X(v)^n\vol(v)\ge n^n$. Even for monomial valuations the difference
between these bounds can be large. For weights $(1,\ldots,1,q)$ the
bound in \eqref{eq:main-vol} is $1/q$, whereas the bound obtained
from the discrepancy alone is $n^n/(q+n-1)^n$.

The gain can be arbitrarily large even over the finer estimate
\eqref{eq:two}, which also takes $v(\fm_P)$ into account. Suppose
$\operatorname{char}k\ne3$ and take $b=6$ and $c=q$ in
Example~\ref{ex:three}, where $q>6$ is an integer. These nonmonomial
valuations have $(c_1,c_2,c_3)=(3,6,q)$, $v(\fm_P)=3$ and
$A_X(v)=q+9$. Theorem~\ref{thm:volume} gives the volume lower bound
$1/(18q)$, while \eqref{eq:two} gives $4/(3(q+6)^2)$. Their ratio is
\[
 \frac{1/(18q)}{4/(3(q+6)^2)}
    =\frac{(q+6)^2}{24q}\longrightarrow\infty
       \qquad\text{as }q\to\infty.
\]

The distinction matters when differentiating a function.
If the pullback of $\dd F$ vanishes to order $\beta$ in the lattice on
the right of \eqref{eq:log-map}, the coefficients of $\dd F$ on $X$
have value at least $\beta-c_n$. Thus one has to keep track of the
largest elementary divisor even when the sum of the $c_i$ is known.
This observation leads to the following application.

\subsection{Purely inseparable covers}\label{ss:intro-cov}
Suppose that $\operatorname{char}k=p>0$ and $n\ge2$.
Let $F$ be a regular function with an isolated critical point at $P$.
Denote by $J_F$ the ideal generated by the coefficients of $\dd F$,
and put $\mu_P(F)=\len_R(R/J_F)$. Let $Q$ be the point over $P$ on
the cover $T$ defined by $w^p=F$. The Tjurina number of the hypersurface
germ $(T,Q)$ is $\tau_Q(T)=p\mu_P(F)$.

\begin{theorem}\label{thm:local}
If $T$ is not Kawamata log terminal at $Q$, then
\begin{equation}\label{eq:intro-mu}
 \mu_P(F)>\frac{n^n p^{\,n-1}}{(p-1)^n},
 \qquad\text{or equivalently}\qquad
 \tau_Q(T)>\left(\frac{np}{p-1}\right)^n .
\end{equation}
\end{theorem}

The singularity of $T$ does not change upon replacing $F$ by
$F-b^p$ for a regular function $b$. On a birational model it is
natural to allow $b$ to be regular only at the generic point of $E$.
The largest possible value of $v(F-b^p)$ then determines the
discrepancy of the unique divisor above $E$. It is also the order of
$\dd F$ in the logarithmic lattice. These two interpretations of the
same integer allow us to apply Theorem~\ref{thm:volume} to $J_F$.

For a smooth projective variety $V$ with an ample line bundle $L$,
a section $a$ of $L^p$ with smooth zero divisor has only finitely
many critical points. Their total length is a Chern number, independent
of $a$. In particular, a single critical point large enough to satisfy
\eqref{eq:intro-mu} may already exceed this total. We carry out the
comparison for Grassmannians.

\begin{theorem}\label{thm:grass}
Let $V=\Gr(r,p)$ be the Grassmannian of $r$-planes in $k^p$, where
$2\le r\le p-2$, and let $L$ be its Pl\"ucker line bundle. For every
$a\in H^0(V,L^p)$ with smooth zero divisor, the cover
\[
 \rho:T=(w^p=a)\ \subset\ \Tot(L)\longrightarrow V
\]
has canonical singularities. In particular, $T$ is a Gorenstein Fano
variety with $\omega_T^{-1}\simeq\rho^*L$.
\end{theorem}

Here $L^p=\omega_V^{-1}$. The hypothesis on $a$ controls its
differential along the zero divisor. All singular points of the cover
lie away from that divisor. In Example~\ref{ex:hess} we give sections
as in the theorem for which the Hessian vanishes at a prescribed
critical point.

\subsection{Relation to previous work}\label{ss:literature}
In characteristic zero the inequalities of de Fernex, Ein and
Musta\c{t}\u{a} \cite[Theorems~1.1 and~1.2]{dFEM04} relate
colength and multiplicity to the log canonical threshold.
The minimum of the normalized volume at a smooth point is discussed
by Li \cite[Proposition~5.2]{Li}. The arc space version of the
volume inequality of de Fernex and Musta\c{t}\u{a}
\cite[Theorem~1.3]{dFM} uses the codimension of a set of arcs.
In Section~\ref{sec:jets} we keep the successive changes in codimension
under projection. Interpolation on the fibers gives a separate weight
for each coordinate. The partial sums $c_1+\cdots+c_i$ are the orders
of the logarithmic Fitting ideals of
\cite[\S\S2.2--2.3]{BBGM}.

A closer comparison is furnished by the inequality for fractional
ideals in \cite[Theorem~2.1]{dFEM03}. In characteristic zero it gives
\eqref{eq:main-vol} when $c_2=\cdots=c_n$, in particular on surfaces.
We give the substitution in Section~\ref{ss:comparison}. The second
proof of Theorem~\ref{thm:volume} uses the surface inversion theorem
of Tanaka \cite[Theorem~5.1]{Tanaka} over a divisorial valuation
ring. It also gives a bound in which the first weight equals $v(\fm_P)$.
This can be strictly smaller than $c_1$ in positive characteristic.

The calculation of the conductor in Section~\ref{sec:covers} agrees
with the formulas of Nagamachi and Takamatsu
\cite[Notation~5.4 and Theorem~5.5]{NT}. We include a direct
calculation over the valuation ring. For the role of admissible critical
points in the study of inseparable covers, see for instance
\cite[Definition~3.7 and Proposition~4.1]{Okada}. In the odd
characteristics of Theorem~\ref{thm:grass}, admissibility requires a
nondegenerate quadratic part. The estimate in
Theorem~\ref{thm:local} applies without this condition.

\section{Valuation ideals and projected jets}\label{sec:jets}

\subsection{The logarithmic lattice}
Throughout Sections~\ref{sec:jets} and~\ref{sec:flag} the characteristic
is arbitrary. We retain the notation of Section~\ref{ss:intro-vol}.
We may replace $X$ by a smooth neighborhood of $P$. Write $R_v$ for
the valuation ring and $K$ for its residue field. The lattice on the
right of \eqref{eq:log-map} at $E$ is
\[
 \Lambda_v=\Om_{R_v/k}+R_v\,\dd\log z
             \ \subset\ \Om_{k(X)/k}.
\]
Changing $z$ by a unit multiple leaves this lattice unchanged. In
particular it depends only on $v$. If $u_2,\ldots,u_n\in R_v$ lift
a separating transcendence basis of $K/k$, then
$\dd\log z,\dd u_2,\ldots,\dd u_n$ form a basis of $\Lambda_v$.
For a nonzero $\eta\in\bigwedge^i\Om_{k(X)/k}$ we write
$\ord_{\Lambda_v}(\eta)$ for the largest $j$ such that
$\eta\in z^j\bigwedge^i\Lambda_v$.

For $f=z^a u$ with $u\in R_v^\times$ we have
\begin{equation}\label{eq:dlog}
 \dd f=z^a(a u\,\dd\log z+\dd u).
\end{equation}
In particular $\dd\fm_P\subset z\Lambda_v$. For a generator
$\omega$ of $\omega_X$ at $P$,
\[
 \ord_{\Lambda_v}(\omega)
   =1+\ord_E(K_Y-\pi^*K_X)=A_X(v).
\]
This proves the assertions about positivity and the sum of the
exponents in the introduction. For $q>0$ we put $A_X(qv)=qA_X(v)$.

\begin{lemma}\label{lem:coords}
After a general $k$-linear change of a regular system of parameters
$x_1,\ldots,x_n$, we have, simultaneously for $1\le i\le n$,
\[
 \ord_{\Lambda_v}(\dd x_1\wedge\cdots\wedge\dd x_i)
       = C_i:=c_1+\cdots+c_i,
 \qquad v(x_1)=v(\fm_P).
\]
\end{lemma}
\begin{proof}
The least order of an $i$-rowed minor of \eqref{eq:log-map} is $C_i$.
A permutation of the parameters puts a set of rows realizing this
order first. The nonvanishing of the corresponding minor after division
by $z^{C_i}$ and reduction modulo $z$ is open in the change of basis.
Indeed its coefficients in $K$ span a finite dimensional $k$-space.
The last assertion is another nonempty open condition. The intersection
of these finitely many open sets has a $k$-point.
\end{proof}

\subsection{A counting lemma}
Let $S_N=k[t]/(t^{N+1})$, considered also as an affine space.
For $u\in S_N$ we use $\ord_t u\ge b$ to mean that
$u\in t^b S_N$. The next lemma concerns ordinary coordinate
projections in the affine space $S_N^n$.

\begin{lemma}\label{lem:count}
Let $Z\subset (tS_N)^n$ be a nonempty irreducible closed subset.
For $0\le i\le n$ let $Z_i$ be the closure of its projection to the
first $i$ coordinates, and set
\[
 B_i=\codim_{S_N^i}Z_i,\qquad B_0=0,\qquad d_i=B_i-B_{i-1}.
\]
Suppose $B_n\le N$. Then $d_i\ge1$. If a nonzero polynomial
$f\in k[x_1,\ldots,x_n]$ has order at least $m$ on $Z$, with
$1\le m\le N$, the exponent $\alpha$ of its leading monomial in
lexicographic order $x_n>\cdots>x_1$ satisfies
\begin{equation}\label{eq:lex}
                  \sum_{i=1}^n d_i\alpha_i\ \ge\ m .
\end{equation}
\end{lemma}

\begin{proof}
The dimension of a general fiber of $Z_i\to Z_{i-1}$ is
$N+1-d_i$. Its last coordinate has zero constant term, so this
dimension is at most $N$. Hence $1\le d_i\le B_n\le N$.
Projection of the last coordinate to $S_{d_i}$ has kernel of
dimension $N-d_i$. The image of a general fiber under this projection
therefore has dimension at least one.

Suppose that $g=\sum_{j=0}^D g_j x_i^j$, with
$g_j\in k[x_1,\ldots,x_{i-1}]$ and $g_D\ne0$, has order at least
$b$ on $Z_i$, where $1\le b\le N$. Fix a general closed point
of $Z_{i-1}$. In its fiber choose $D+1$ last coordinates with
pairwise distinct images in $S_{d_i}$. Lift them to series
$u_0,\ldots,u_D$ in $k[[t]]$ and lift the fixed first $i-1$
coordinates once and for all to a tuple $\xi$ of series. Then
$\ord_t(u_j-u_l)\le d_i$ for $j\ne l$. Interpolation over $k((t))$
gives
\[
 g_D(\xi)=\sum_{j=0}^D
      \frac{g(\xi,u_j)}{\prod_{l\ne j}(u_j-u_l)}.
\]
All numerators have order at least $b$, independently of the lifts.
Consequently $g_D(\xi)$ has order at least $b-Dd_i$. If positive,
this bound is a closed condition on the truncated tuple and holds
on all of $Z_{i-1}$. There is no restriction on $D$ in this argument.

Starting with $f$, pass successively to the leading coefficient
in each variable. At the $i$-th projection the loss in the lower
bound is at most $d_i\alpha_i$. If the sum in \eqref{eq:lex} were
less than $m$, the final nonzero scalar would have positive order.
\end{proof}

\subsection{Jets transverse to a divisor}
For a variety $U$ let $J_N(U)$ denote its scheme of $N$-jets. Choose
parameters as in Lemma~\ref{lem:coords}. After shrinking the two
varieties, the $x_i$ give an \'etale map to $\A^n$ near $P$, and
$z,u_2,\ldots,u_n$ give \'etale coordinates on an open set
$U\subset Y$ meeting $E$. Take $N>\max\{m,C_n\}$. Let $W$ be the
locally closed subset of $J_N(U)$ consisting of jets based on $E$
and satisfying $\ord_t z=1$. It is smooth and irreducible, as is
seen in these \'etale coordinates. Write $Z$ for the closure of
the image of $W$ under the jet map of $(x_1,\ldots,x_n)$, and
use $Z_i,B_i,d_i$ as in Lemma~\ref{lem:count}.

\begin{lemma}\label{lem:rank}
For each $1\le i\le n$ one has $B_i\le C_i$.
\end{lemma}
\begin{proof}
Let $M_i$ be the matrix of the first $i$ differentials in the
basis $\dd\log z,\dd u_2,\ldots,\dd u_n$. A tangent vector to $W$
at a general closed jet $\gamma$ has
\[
 \delta z\in tS_N=z(\gamma)S_N,\qquad
 \delta u_j\in S_N.
\]
On writing $\delta z=z(\gamma)a$, the image of the tangent map is
exactly the image of $M_i(\gamma):S_N^n\to S_N^i$. The ambiguity in
$a$ lies in its kernel, since the first column is divisible by $z$.

Lift $\gamma$ to an arc on $U$. The minimum order of the maximal
minors of the resulting matrix over $k[[t]]$ is $C_i$. Indeed all
these minors are divisible by $z^{C_i}$, and after division at
least one is a unit at a general point of $E$. Transversality gives
$\ord_t z=1$. Thus the $i$ elementary divisor exponents of the
matrix have sum $C_i$ and are all less than $N+1$. Reduction
modulo $t^{N+1}$ gives a map of $k$-rank $i(N+1)-C_i$.

The image of a general jet lies in the smooth locus of the reduced
variety $Z_i$. The rank just computed is at most $\dim Z_i$.
This proves the assertion, including when the map to $Z_i$ is
inseparable.
\end{proof}

\begin{lemma}\label{lem:product}
Suppose $d_1,\ldots,d_n$ are positive real numbers and
$B_i=\sum_{j\le i}d_j\le C_i$ for all $i$. Then
$\prod_i d_i\le\prod_i c_i$. Equality forces $d_i=c_i$ for every $i$.
\end{lemma}
\begin{proof}
By concavity of the logarithm and summation by parts,
\[
 \begin{aligned}
 \sum_i\log\frac{d_i}{c_i}
 &\le \sum_i\frac{d_i-c_i}{c_i}\\
 &=\sum_{i<n}(B_i-C_i)
       \left(\frac1{c_i}-\frac1{c_{i+1}}\right)
          +\frac{B_n-C_n}{c_n}\ \le\ 0 .
 \end{aligned}
\]
The first inequality is strict if any $d_i\ne c_i$.
\end{proof}

\begin{proof}[First proof of Theorem~\ref{thm:volume}]
For a polynomial $f(x_1,\ldots,x_n)\in\fa_m(v)$ the pullback of $f$
is divisible by $z^m$ near the generic point of $E$. The condition
$\ord_t f\ge m$ holds on a dense subset of $Z$ and hence on $Z$.
Lemmas~\ref{lem:count} and~\ref{lem:rank} show that the monomials
with $\sum d_i\alpha_i<m$ are linearly independent modulo $\fa_m(v)$.
In particular,
\begin{equation}\label{eq:count}
 \len_R(R/\fa_m(v))\ \ge\
 \#\{\alpha\in\Z_{\ge0}^n\mid \textstyle\sum d_i\alpha_i<m\}
 \ \ge\ \frac{m^n}{n!\prod_i d_i}.
\end{equation}
For the last inequality, round each coordinate of a point in the
real simplex down to the nearest integer. The resulting unit cubes
cover the simplex. Applying Lemma~\ref{lem:product} and taking
the upper limit proves \eqref{eq:main-vol}.

For sharpness take a primitive vector of positive integral weights
$(a_i)$ on $\A^n$. Complete it to the first column of a unimodular
integer matrix $U$ and set
\[
 x_i=z^{a_i}\prod_{j=2}^n u_j^{U_{ij}}
        \quad\text{on }\A^1\times(\mathbb G_m)^{n-1}.
\]
This birational chart realizes the monomial valuation along $z=0$.
In the logarithmic basis the matrix is $\operatorname{diag}(x_i)U$.
Its elementary divisor exponents are the $a_i$ in increasing order,
in every characteristic. Counting monomials gives
$\vol(v)=1/\prod_i a_i$.
\end{proof}

\section{Restriction to coordinate subfields}\label{sec:flag}

We give a second proof of Theorem~\ref{thm:volume}. The weights
obtained here are independent of $m$. The first weight will enter
the equality argument for Theorem~\ref{thm:local}.

\subsection{Discrepancies of the restrictions}
Choose parameters as in Lemma~\ref{lem:coords} and put
\[
 K_i=k(x_1,\ldots,x_i),\qquad v_i=v|_{K_i},\qquad
 A_i=A_{\A^i}(v_i),\qquad A_0=0.
\]
We keep the original scale of each restriction. Indeed $v_i$
is nontrivial, and its residue field has transcendence degree $i-1$
over $k$. The increase in residue transcendence degree from $K_i$
to $k(X)$ is at most $n-i$. The opposite bound follows from
Abhyankar's inequality over $k$. Thus $v_i=e_i\ord_{F_i}$ for a
prime divisor $F_i$ over $\A^i$ and a positive integer $e_i$, and
$A_i=e_i A_{\A^i}(\ord_{F_i})$. Compare \cite[Lemma~2.3]{dFM}.

\begin{lemma}\label{lem:flag}
For $1\le i\le n$ one has $A_i\le C_i$. Moreover, if
$g=\sum_{j=0}^D a_j x_i^j\in K_{i-1}[x_i]$, with $a_D\ne0$, then
\begin{equation}\label{eq:one-var}
 v_i(g)\le v(a_D)+D(A_i-A_{i-1}),
\end{equation}
where $K_0=k$.
\end{lemma}

\begin{proof}
Take a uniformizer $u$ at $F_i$ and lift a separating transcendence
basis of its residue field to $b_2,\ldots,b_i$. At $F_i$ one has
\[
 \dd x_1\wedge\cdots\wedge\dd x_i
   =a\,u^{A_i/e_i}\dd\log u\wedge\dd b_2\wedge\cdots\wedge\dd b_i
\]
with $a$ a unit. Each factor of the logarithmic wedge on the right
belongs to $\Lambda_v$ after pullback, by \eqref{eq:dlog}. Since
$v(u)=e_i$, Lemma~\ref{lem:coords} gives $C_i\ge A_i$.
This argument allows additional vanishing upon pullback.

For $i=1$, \eqref{eq:one-var} follows from $A_1=v(x_1)$.
We may also assume $D>0$. Let $i\ge2$, put $B=\cO_{v_{i-1}}$ and
write $u$ now for a uniformizer of $B$. Consider the regular surface
and its closed fiber
\[
 S=\Spec B[x_i],\qquad C=(u=0).
\]
The center of $v_i$ on $S$ is the closed point $(u,x_i)$.
Choose a coefficient $a_*$ of least value among the nonzero $a_j$.
Then $g_0=g/a_*$ belongs to $B[x_i]$, and its reduction on $C$ is a
nonzero polynomial of degree at most $D$. Each coefficient of its
divisor is at most $D$, even over the possibly imperfect residue
field of $B$. Hence $(C,\Div(g_0|_C)/D)$ is log canonical. By
inversion of adjunction for excellent surfaces
\cite[Theorem~5.1]{Tanaka},
\[
 \left(S,C+\frac{1}{D}\Div(g_0)\right)
       \quad\text{is log canonical along } C .
\]
Here $B$ is essentially of finite type over $k$ and $S$ is affine
over $B$, so the hypotheses on the base and on quasi-projectivity
are satisfied.

We record explicitly the discrepancy on this surface. Realize $B$
at the generic point of $F_{i-1}$ on a smooth open part $U$ of
a model over $\A^{i-1}$. The surface $S$ is obtained from
$U\times\A^1$ by localization on $U$. The center of $v_i$ dominates
$F_{i-1}$, so localization preserves the discrepancy in question.
The coefficient of $F_{i-1}\times\A^1$ in the relative canonical
divisor over $\A^i$, with the reduced fiber added, is
$A_{i-1}/e_{i-1}$. This follows by wedging the preceding volume form
in dimension $i-1$ with $\dd x_i$. Since $v_i(u)=e_{i-1}$, we obtain
\[
 A_{S,C}(v_i)=A_i-A_{i-1}.
\]
Thus $v_i(g_0)\le D(A_i-A_{i-1})$. Adding
$v(a_*)\le v(a_D)$ proves \eqref{eq:one-var}.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:volume}]
Put $d_i=A_i-A_{i-1}$. Taking $g=x_i$ in
\eqref{eq:one-var} gives $d_i\ge v(x_i)>0$. Applying the same
inequality successively to the leading coefficients of a polynomial
$f$ gives $v(f)\le\sum_i d_i\alpha_i$, where $\alpha$ is the leading
exponent used in Lemma~\ref{lem:count}. Now \eqref{eq:count} applies
with these $d_i$. Their partial sums are $A_i\le C_i$, so
Lemma~\ref{lem:product} gives the result.
\end{proof}

\begin{corollary}\label{cor:flag}
If $\vol(v)=1/\prod_i c_i$, then $v(\fm_P)=c_1$.
For $n\ge2$, without assuming equality, there exist positive
integers $w_i$ such that
\[
 w_1=v(\fm_P),\qquad w_n\ge c_n,\qquad
 \sum_i w_i=A_X(v),\qquad \vol(v)\ge\frac1{\prod_i w_i}.
\]
\end{corollary}
\begin{proof}
In the equality case Lemma~\ref{lem:product} forces $d_i=c_i$
for every $i$, and $d_1=v(x_1)=v(\fm_P)$. For the second assertion
keep $w_i=d_i$ for $i<n$ and put $w_n=A_X(v)-A_{n-1}$.
The inequalities $A_{n-1}\le C_{n-1}$ and $A_n\le A_X(v)$ give
$w_n\ge c_n$ and $w_n\ge d_n$, respectively.
\end{proof}

\subsection{Comparison with discrepancy bounds}\label{ss:comparison}
Put $d=v(\fm_P)$ and $A=A_X(v)$. For $n\ge2$ the second proof and
the arithmetic-geometric mean inequality on the last $n-1$ weights
give
\begin{equation}\label{eq:two}
 \len_R(R/\fa_m(v))\ge
       \frac{m^n(n-1)^{n-1}}{n!\,d(A-d)^{n-1}}.
\end{equation}
In characteristic zero this also follows directly from
\cite[Theorem~2.1]{dFEM03}. Indeed, take $I=\fa_m(v)$ and a general
smooth hyperplane $H$ through $P$ with $v(H)=d$. Set
\[
 b=\frac{m(A-nd)}{nd(A-d)},\qquad
 u=\frac{m-bd}{A}=\frac{m(n-1)}{n(A-d)} .
\]
We have $A\ge nd$, so $b\ge0$. The valuation $v$ shows that
$(X,(V(I)-bH)/u)$ is not log terminal at $P$. The cited theorem
gives $n!\len_R(R/I)\ge n^n u^{n-1}(u+b)$, which is
\eqref{eq:two} since $u+b=m/(nd)$.

In characteristic zero, \eqref{eq:dlog} gives $d=c_1$ by taking
$f$ of value $d$. Thus \eqref{eq:two} recovers the colength
bound of Theorem~\ref{thm:volume} if $c_2=\cdots=c_n$. In dimension
two the argument over the surface $S$ above already gives
$\vol(v)\ge1/(d(A-d))$ in every characteristic.

\begin{remark}\label{rem:derivatives}
There is a short proof of the full product bound in characteristic
zero. For the first $i$ rows in Lemma~\ref{lem:coords}, the least
orders of the minors of sizes $1,\ldots,i$ are $C_1,\ldots,C_i$.
Consequently the largest elementary divisor exponent of this
rectangular matrix is $c_i$. For $f\in k[x_1,\ldots,x_i]$,
expressing $\dd f$ in this matrix gives
\[
 v(\partial f/\partial x_i)\ge v(f)-c_i.
\]
If $D$ is the degree in $x_i$, differentiating $D$ times recovers
$D!$ times the leading coefficient. Iteration gives the monomial
count with weights $c_i$. In positive characteristic $D!$ may vanish,
and the resulting estimate on the leading coefficient can fail.
\end{remark}

\begin{example}\label{ex:wild}
In characteristic $p>0$ take $x=z^p(1+zu)$ and $y=zx$.
Since $z=y/x$ and $u=(x/z^p-1)/z$, we have $k(x,y)=k(z,u)$.
For $v=\ord_z$ the matrix in the basis $\dd\log z,\dd u$ is
\[
 z^{p+1}
 \begin{pmatrix}u&1\\1+2zu&z\end{pmatrix}.
\]
The determinant of the inner matrix is $-1-zu$. Thus
$c_1=c_2=p+1$ but $v((x,y))=p$. In particular, the volume inequality
is strict by Corollary~\ref{cor:flag}. Moreover,
\[
 v(y^p-x^{p+1})=p(p+1)+1>p c_2 .
\]
The polynomial is monic in $y$. This illustrates why the proof by jets
uses the $d_i$ before passing to the $c_i$.
\end{example}

\begin{example}\label{ex:three}
The product in Theorem~\ref{thm:volume} can vary with $A$ and $d$
fixed even for nonmonomial valuations. Suppose
$\operatorname{char} k\ne3$ and let $5<b<c$ be integers. In the
rational function field $k(s,u,w)$ put
\[
 x=s^3,\qquad y=s^4+s^b u,\qquad z=s^5+s^c w.
\]
Restrict the $s$-adic valuation to $k(x,y,z)$. The element $t=y/x$
has value one, and the residues of
\[
 \frac{y^3-x^4}{t^{b+8}},\qquad
 \frac{z^3-x^5}{t^{c+10}}
\]
are $3u$ and $3w$. The restricted valuation is divisorial and
normalized. Its logarithmic lattice pulls back to the full logarithmic
lattice upstairs, since $t/s$ is a unit and these residues form a
separating transcendence basis. Using $\dd x=3s^3\dd\log s$ to clear
the first column gives $(c_1,c_2,c_3)=(3,b,c)$.

Every regular parameter at the origin has value at most five, since
the three linear terms have distinct values and every quadratic term
has value at least six. Thus the valuation cannot be monomial in any
regular system of parameters. Keeping $b+c$ fixed keeps $A=3+b+c$
and $d=3$ fixed, while the product $3bc$ can vary.
\end{example}

\section{Singularities of purely inseparable covers}\label{sec:covers}

Assume from now on that $\operatorname{char}k=p>0$. Let $X$ be
smooth of dimension $n\ge2$ and $F$ a regular function on $X$.
We first suppose only that $\dd F\ne0$ at the generic point and that
the hypersurface $T=(w^p=F)$ is normal. It is integral, since $F$
is not a $p$-th power in $k(X)$. Its canonical sheaf is invertible.

\subsection{Approximation by a \texorpdfstring{$p$}{p}-th power}
Fix a closed point $P\in X$ and a normalized divisorial valuation
$v=\ord_E$ centered at $P$. The extension of the valuation ring to
$k(T)$ is unique. Write $v'$ for the normalized valuation upstairs
and $v'|_{k(X)}=e v$. Put
\begin{equation}\label{eq:beta}
 \beta=\max_{b\in k(X)}v(F-b^p),\qquad \lambda=\frac{p}{p-1}.
\end{equation}

\begin{lemma}\label{lem:beta}
The maximum in \eqref{eq:beta} is finite, is attained in $R_v$ and
equals $\ord_{\Lambda_v}(\dd F)$. If $F-b^p=z^\beta u$ realizes the
maximum, then either $p\nmid\beta$, or $p\mid\beta$ and the residue
$\bar u\in K$ is not a $p$-th power.
\end{lemma}
\begin{proof}
A $p$-th root of $F(P)$ gives a positive value. Every $b$ giving a
positive value belongs to $R_v$. Since $\dd F=\dd(F-b^p)\ne0$,
\eqref{eq:dlog} gives a finite upper bound for these integers.
At a maximum with $p\mid\beta$, if $\bar u=\bar c^p$ we could
replace $b$ by $b+z^{\beta/p}c$, a contradiction.

Modulo $z\Lambda_v$, the image of $z^{-\beta}\dd F$ has logarithmic
coefficient $\beta\bar u$ and ordinary differential part $\dd\bar u$.
If the former vanishes, the latter is nonzero, since the kernel of
$\dd:K\to\Om_{K/k}$ is $K^p$ over the perfect field $k$.
\end{proof}

\begin{proposition}\label{prop:discrepancy}
With the above notation the log discrepancy of $v'$ on $T$ is
\begin{equation}\label{eq:discrepancy}
 A_T(v')=e\left(A_X(v)-\frac{p-1}{p}\beta\right).
\end{equation}
\end{proposition}
\begin{proof}
Let $y=w-b$ for a best approximation in Lemma~\ref{lem:beta}, so
$y^p=z^\beta u$. Put $S=R_v[y]$ and let $S'$ be its normalization,
the discrete valuation ring of $v'$. We compute the conductor
$\{a\in S'\mid aS'\subset S\}$.

If $p\nmid\beta$, then $e=p$, as $v'(y)=e\beta/p$ is integral.
If $p\mid\beta$, the residue of $y/z^{\beta/p}$ generates a purely
inseparable extension of $K$ of degree $p$, so $e=1$. In both cases
we have, for $a_i\in k(X)$,
\[
 v'\left(\sum_{i=0}^{p-1}a_i y^i\right)
       =\min_i\left\{e v(a_i)+\frac{ei\beta}{p}\right\}.
\]
In the first case the finite values on the right are distinct
modulo $p$. In the second, cancellation of terms of lowest order is
excluded by linear independence of the first $p$ powers of the
residue of $y/z^{\beta/p}$.

Membership in $S$ is equivalent to $a_i\in R_v$ for all $i$.
The largest value of an element of $k(T)$ outside $S$ is therefore
$e((p-1)\beta/p-1)$, attained by $y^{p-1}/z$. The conductor is the
largest $S'$-ideal contained in $S$. Its exponent is
\begin{equation}\label{eq:conductor}
 c=1-e+\frac{e(p-1)\beta}{p}
  =\begin{cases}
    (p-1)(\beta-1)&\text{if }p\nmid\beta,\\
    (p-1)\beta/p&\text{if }p\mid\beta .
   \end{cases}
\end{equation}

For the canonical divisor calculation take a model $Y\to X$
carrying $E$, smooth near its generic point. Form
$T_Y=T\times_X Y$ and let $\nu:\widetilde T_Y\to T_Y$ be its
normalization. At the generic point above $E$ these are the rings
$S$ and $S'$. Hypersurface adjunction, applied to the same monic
equation over $Y$ and $X$, identifies the relative canonical divisor
of $T_Y$ over $T$ with the pullback of $K_Y-\pi^* K_X$. The
identifications agree on the common birational open set. In
particular the coefficient after pullback to $\widetilde T_Y$ is
$e(A_X(v)-1)$.

Finite duality identifies the canonical module of $S'$ with
$\Hom_S(S',\omega_S)$. As $\omega_S$ is invertible, this is
$\omega_S$ tensored with the conductor, since $\Hom_S(S',S)$ consists
of multipliers in the common fraction field taking $S'$ into $S$.
Normalization thus subtracts $c$ from the coefficient. Adding one
and using \eqref{eq:conductor} gives
$A_T(v')=1+e(A_X(v)-1)-c$, as asserted.
\end{proof}

\begin{remark}
To relate \eqref{eq:conductor} to the coefficient field convention
in \cite[Theorem~5.5]{NT}, choose $u_0\in R_v$ whose residue is
transcendental over $k$. This is possible since $n\ge2$. The element
$x=F+u_0^p$ has transcendental residue and hence $k(x)\subset R_v$.
Its residue is a $p$-th power in $K$, and $\dd x=\dd F\ne0$.
The approximation number $q(x)$ of \cite[Notation~5.4]{NT} is
$\beta$, and adjoining $x^{1/p}$ gives $S$. The two conductor
exponents in that theorem are exactly \eqref{eq:conductor}.
\end{remark}

\subsection{The colength of the critical ideal}
We first record a consequence of the definition of volume. It will
also be applied to a change of generators of the critical ideal.

\begin{lemma}\label{lem:parameters}
Let $I=(g_1,\ldots,g_n)$ be an $\fm_P$-primary parameter ideal in
$R$. If $v(g_i)\ge b_i$ for positive integers $b_i$, then
\[
              \len_R(R/I)\ge b_1\cdots b_n\,\vol(v).
\]
\end{lemma}
\begin{proof}
Take a common multiple $b$ of the $b_i$ and put
$I'=(g_i^{b/b_i}\mid 1\le i\le n)$. As the parameters form a regular
sequence,
\[
 \len_R(R/I')=\frac{b^n}{\prod b_i}\len_R(R/I),\qquad
 \len_R(R/(I')^j)=\binom{j+n-1}{n}\len_R(R/I').
\]
The second identity follows from the polynomial description of the
associated graded ring of a regular sequence. Now
$(I')^j\subset\fa_{jb}(v)$. Divide the resulting colength
inequality by $(jb)^n/n!$ and take the upper limit. It suffices to
use multiples of $b$, since the colengths are nondecreasing and
$(j+1)/j$ tends to one.
\end{proof}

Suppose now that $P$ is an isolated critical point of $F$. After
shrinking $X$, the only singular point of $T$ lies over $P$. As
$n\ge2$, Serre's criterion gives normality. In \'etale coordinates
$x_1,\ldots,x_n$ write
\[
           \dd F=\sum_i g_i\,\dd x_i,\qquad J_F=(g_1,\ldots,g_n).
\]
The Tjurina algebra at $Q$ is
\[
          (R/J_F)[w]/(w^p-F).
\]
Indeed the derivative with respect to $w$ is zero, and the algebra
displayed is already local. It is free of rank $p$ over $R/J_F$.
This proves $\tau_Q(T)=p\mu_P(F)$. In particular the Milnor number
used here is that of the function on $X$. The partial derivatives of
the covering equation alone generate an ideal of infinite colength
in the ambient local ring.

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Since $T$ is smooth off $Q$, a divisor witnessing failure of klt
has center $Q$. Its normalized valuation $v'$ restricts to $e v$
for a normalized divisorial valuation $v$ centered at $P$. Here
divisoriality follows also from finiteness of the field extension.
By Proposition~\ref{prop:discrepancy},
\begin{equation}\label{eq:threshold}
        \beta\ge\lambda A_X(v)=\lambda\sum_{i=1}^n c_i .
\end{equation}
By Lemma~\ref{lem:beta}, $\dd F\in z^\beta\Lambda_v$. Diagonalizing
\eqref{eq:log-map} over $R_v$ shows that
\[
             v(J_F)\ge D:=\beta-c_n>0 .
\]
Indeed the coefficient of the $i$-th basis vector on the source
has value at least $\beta-c_i$, and an invertible change of basis
preserves the ideal of coefficients in $R_v$. Lemma~\ref{lem:parameters}
and Theorem~\ref{thm:volume} give
\begin{equation}\label{eq:local-chain}
 \mu_P(F)\ \ge\ D^n\vol(v)\ \ge\ \frac{D^n}{\prod_i c_i}
 \ \ge\ n^n\lambda^{n-1}(\lambda-1).
\end{equation}
For the last step apply the arithmetic-geometric mean inequality to
the $n$ summands on the right in
\[
 D\ge\lambda c_1+\cdots+\lambda c_{n-1}+(\lambda-1)c_n .
\]
The last term of \eqref{eq:local-chain} is
$M(n,p):=n^n p^{\,n-1}/(p-1)^n$.

\smallskip
\noindent\emph{Exclusion of equality.}
Suppose $\mu_P(F)=M(n,p)$. Then every inequality in
\eqref{eq:local-chain} is an equality. For some positive integer $s$
we have
\begin{equation}\label{eq:equal}
 c_1=\cdots=c_{n-1}=s,\qquad c_n=ps,\qquad
 \vol(v)=\frac{1}{p s^n},\qquad \mu_P(F)=D^n\vol(v).
\end{equation}
Corollary~\ref{cor:flag} gives $v(\fm_P)=s$. Reorder the parameters
so that $v(x_n)=s$. In the residue field $K$ of $R_v$ put
\[
 f_i=\overline{x_i/z^s},\qquad h_i=\overline{g_i/z^D}.
\]

We claim that the $h_i$ satisfy no nonzero homogeneous relation over
$k$. Indeed, suppose $H(h_1,\ldots,h_n)=0$, where $H$ is a nonzero
homogeneous polynomial of degree $a>0$. Make a constant invertible
linear change of the generators $g_i$ so that in the new variables
the coefficient of the first variable to the power $a$ in $H$ is
nonzero. This is possible over the infinite field $k$. Denote the
new generators by $g'_i$, and write $G=H(g_1,\ldots,g_n)$ in terms
of them. Modulo $(g'_2,\ldots,g'_n)$ it is a nonzero constant times
$(g'_1)^a$. Consequently $(G,g'_2,\ldots,g'_n)$ has colength
$a\mu_P(F)$. But $v(G)\ge aD+1$, so Lemma~\ref{lem:parameters} gives
\[
 a\mu_P(F)\ \ge\ (aD+1)D^{n-1}\vol(v)\ >\ a\mu_P(F),
\]
a contradiction. In particular $[h_1:\cdots:h_n]$ has transcendence
degree $n-1$ over $k$.

On the other hand the $f_i$ do satisfy a nonzero homogeneous relation.
Otherwise the lowest homogeneous part of any element of $R$ in
the parameters $x_i$ would give its value without cancellation.
We would have $v=s\ord_P$ and $\vol(v)=1/s^n$, contrary to
\eqref{eq:equal}. Choose a nonzero homogeneous relation $B(f)=0$
of least positive degree. At least one partial derivative of $B$
is nonzero, since otherwise $B$ would be a $p$-th power over $k$.
Minimality of the degree now gives $\nabla B(f)\ne0$.

Divide the rows $\dd x_i$ of \eqref{eq:log-map} by $z^s$ and reduce
modulo $z$. With the splitting of $\Lambda_v/z\Lambda_v$ given by
$\dd\log z$, these rows are
\begin{equation}\label{eq:rows}
             (s f_i,\dd f_i)\in K\oplus\Om_{K/k}.
\end{equation}
Their rank is $n-1$ by \eqref{eq:equal}. Euler's identity and
$\dd B(f)=0$ show that $\nabla B(f)$ lies in the left kernel. The
vector $h$ lies there as well, since $\dd F=\sum_i g_i\,\dd x_i$
has logarithmic order $\beta=D+ps>D+s$. Thus
\[
                  [h_1:\cdots:h_n]=[\nabla B(f)] .
\]
The right side is defined over $k(f_1/f_n,\ldots,f_{n-1}/f_n)$, a
field of transcendence degree at most $n-2$ by the relation $B(f)=0$.
This contradicts the claim about the $h_i$. Hence the inequality is
strict.
\end{proof}

\subsection{A hyperplane section of the critical scheme}
The same argument gives a local estimate when the critical scheme
has dimension one. In this case we keep the normality assumption
on $T$ and specify the center of the divisor.

\begin{corollary}\label{cor:slice}
Suppose that $A_T(v')\le0$ for a divisor with center the closed
point $Q$ over $P$. If $l\in\fm_P$ and $g_1,\ldots,g_{n-1}\in J_F$
generate, together, an $\fm_P$-primary ideal $I$, then
\[
            \len_R(R/I)> M(n-1,p).
\]
\end{corollary}
\begin{proof}
Choose $w_i$ as in Corollary~\ref{cor:flag}. We have
$v(l)\ge w_1$ and $v(g_i)\ge\beta-c_n\ge\beta-w_n$.
By Lemma~\ref{lem:parameters},
\[
 \len_R(R/I)\ge
       \frac{(\beta-w_n)^{n-1}}{w_2\cdots w_n}.
\]
Since $\beta\ge\lambda\sum_i w_i>\lambda\sum_{i=2}^n w_i$, the
arithmetic-geometric mean argument in \eqref{eq:local-chain}, now
with $n-1$ summands, gives the strict inequality.
\end{proof}

The choice $w_1=v(\fm_P)$ is essential to this argument. As
Example~\ref{ex:wild} shows, the estimate $v(l)\ge c_1$ can
fail even for a general linear form.

\section{Covers of Grassmannians}\label{sec:grass}

\subsection{The length of the critical scheme}
Let $V$ be a smooth projective $n$-fold, $n\ge2$, and let $L$ be
an ample line bundle. A section $a\in H^0(V,L^p)$ defines a finite
flat cover $\rho:T\to V$ of degree $p$ by the equation $w^p=a$ in
$\Tot(L)$, where $w$ is the tautological section of the pullback
of $L$. The differentials of the local representatives of $a$
give a global section
\[
             \dd a\in H^0(V,\Om_{V/k}\otimes L^p)
\]
because the transition functions of $L^p$ have zero differential.

\begin{proposition}\label{prop:global}
Suppose that the zero divisor $H$ of $a$ is smooth. Then $T$ is
normal with isolated singularities, and
\[
 \sum_{Q\in\operatorname{Sing}T}\tau_Q(T)
       =p\int_V c_n(\Om_{V/k}\otimes L^p).
\]
In particular $T$ has canonical singularities if
\begin{equation}\label{eq:test}
 N(V,L):=\int_V c_n(\Om_{V/k}\otimes L^p)
            \ \le\ M(n,p)=\frac{n^n p^{n-1}}{(p-1)^n}.
\end{equation}
\end{proposition}

\begin{proof}
The divisor $H$ is nonempty and reduced, so the equation defines
an integral cover. The critical scheme $Z=Z(\dd a)$ is disjoint from
$H$. A positive dimensional closed subset of $V$ contains a curve
and must meet the ample divisor $H$. Thus $Z$ is finite. The
Jacobian criterion identifies its support with the image of the
singular locus of $T$, and normality follows since $T$ is a
hypersurface of dimension at least two.

The length of $Z$ is the top Chern number in \eqref{eq:test}, since
the zero scheme has the expected codimension
\cite[\S14.1]{Fulton}. At a point $P$ this length is locally
$\mu_P(F)$ for any local representative $F$ of $a$. The formula for
the sum follows from $\tau_Q(T)=p\mu_P(F)$. If \eqref{eq:test}
holds, Theorem~\ref{thm:local} rules out a non-klt point. Finally
$T$ is Gorenstein, so all discrepancies are integral and klt implies
canonical.
\end{proof}

\subsection{A Chern number estimate}\label{ss:chern}
We now take $V=\Gr(r,p)$ and $L=\det\cS^*$ for the tautological
subbundle $\cS$. Write $\cQ$ for the tautological quotient bundle.
By duality we may assume $2\le r\le(p-1)/2$. Put
\[
 b=p-r,\qquad n=rb,\qquad h=c_1(L),\qquad D_r=\int_V h^n .
\]
The tangent bundle $T_V=\cS^*\otimes\cQ$ is globally generated
and $c_1(T_V)=ph$. All Chern numbers below are computed in the
Chow ring, with rational coefficients when using the Chern character.

\begin{lemma}\label{lem:chern}
With the preceding notation one has
\[
 N(V,L)\le \frac{p^{n-2}D_r}{2}
      \left(p^2-2-\frac{(p-2r)^2}{n-1}\right)
         <\frac{p^nD_r}{2}.
\]
\end{lemma}
\begin{proof}
Let $\sigma=ph$ and $e_i=\int_V c_i(T_V)\sigma^{n-i}$ for
$0\le i\le n$. By the splitting principle,
\[
 N(V,L)=\sum_{i=0}^n(-1)^i e_i,\qquad e_0=e_1.
\]
We claim $e_i\ge e_{i+1}\ge0$ for $1\le i<n$. Indeed, $c_{i+1}$
and $c_1c_i-c_{i+1}$ are Schur polynomials of the Chern roots,
corresponding to a column and a hook, respectively. For a globally
generated vector bundle the associated classes are pullbacks of
Schubert classes under a morphism to a Grassmannian of quotients.
Their degrees against powers of $\sigma$ are nonnegative. To see
this, push forward a general complete intersection representing
the power of $\sigma$ and intersect with a general translate of the
Schubert variety. This follows also from Schubert duality and the
Pieri rule \cite[\S14.7]{Fulton}. Pairing the terms beginning with
$-e_3+e_4$ now gives $N(V,L)\le e_2$.

Write $\sigma_2=c_2(\cQ)$ and $\sigma_{11}=c_2(\cS^*)$.
The tautological sequence gives $h^2=\sigma_2+\sigma_{11}$ and
\begin{equation}\label{eq:ch2}
 2\ch_2(T_V)=2h^2+(p-2r)(\sigma_2-\sigma_{11}).
\end{equation}
For example, expand $\ch(\cS^*)(p-\ch(\cS))$ through degree two,
as in \cite[\S3.4]{AC}. By the Pieri rule,
\[
 \begin{aligned}
  \int_V \sigma_2 h^{n-2}
      &=D_r\,\frac{(b-1)(r+1)}{2(n-1)},\\
  \int_V \sigma_{11} h^{n-2}
      &=D_r\,\frac{(r-1)(b+1)}{2(n-1)} .
 \end{aligned}
\]
Indeed the two integrals count standard tableaux of the complementary
shapes $(b^{r-1},b-2)$ and $(b^{r-2},b-1,b-1)$. For clarity, for a
partition $\gamma$ with at most $r$ parts the hook length formula is
\[
 f^\gamma=|\gamma|!\,
       \frac{\prod_{1\le i<j\le r}(\gamma_i-\gamma_j+j-i)}
            {\prod_{i=1}^r(\gamma_i+r-i)!}.
\]
Dividing the two counts by $f^{(b^r)}=D_r$ gives the displayed
fractions. Their difference is $(b-r)/(n-1)$ after division by
$D_r$. Substitution into $2c_2(T_V)=\sigma^2-2\ch_2(T_V)$ proves
the lemma.
\end{proof}

\subsection{The degree comparison}
The rectangular hook length formula gives
\begin{equation}\label{eq:degree}
          D_r=n!\prod_{i=0}^{r-1}\frac{i!}{(p-r+i)!}.
\end{equation}
\begin{lemma}\label{lem:degree}
For every prime $p\ge7$ and $2\le r\le(p-1)/2$ one has
\[
                \frac{p D_r}{2}\left(\frac{p-1}{n}\right)^n<1.
\]
\end{lemma}
\begin{proof}
Let $H_r$ be the geometric mean of the hook lengths of the
$r$ by $p-r$ rectangle. Since $n$ varies with $r$, we take the
$n$-th root of the entire expression, including the factor $1/2$.
By \eqref{eq:degree} this gives
\begin{equation}\label{eq:root}
        (p/2)^{1/n}\ \frac{(n!)^{1/n}}{n}\ \frac{p-1}{H_r}.
\end{equation}
For fixed $p$ this is nonincreasing in $r$ in the indicated range.
We give the details.

The first factor decreases with $n$. For the second put
$L_n=n^{-1}\sum_{i=1}^n\log(i/n)$. Write $i/n$ as the convex
combination of $i/(n+1)$ and $(i+1)/(n+1)$ with weights $1-i/n$
and $i/n$. Concavity of the logarithm gives
\[
 L_n\ge\frac{n-1}{n^2}\sum_{i=1}^n\log\frac{i}{n+1}
       \ge L_{n+1}.
\]
For the last factor observe that a hook length $j$ occurs
$\min(j,p-j,r)$ times, for $1\le j\le p-1$. Pairing $j$ with
$p-j$ expresses $\log H_r$ as the weighted mean of
\[
 \tfrac12\log(j(p-j)),\quad 1\le j\le(p-1)/2,
 \qquad\text{with weights }\min(j,r).
\]
These numbers increase with $j$. On replacing $r$ by $r+1$ only
the weights on the upper tail $j\ge r+1$ change, all by the same
factor $(r+1)/r$. Hence $H_r$ does not decrease.

It remains to check $r=2$. Set $m=p-2\ge5$. Twice the quantity
in the lemma is then
\[
 U_m=\frac{m+2}{m+1}\frac{\binom{2m}{m}}{4^m}
                   \left(1+\frac1m\right)^{2m}.
\]
The first factor decreases. The ratio of successive middle factors
is $1-1/(2m+2)$. For the last factor we have
\[
 \frac{\dd}{\dd x}\big(2x\log(1+1/x)\big)
    =2\int_0^{1/x}\frac{t}{(1+t)^2}\,\dd t\ \le\ \frac1{x^2}.
\]
Thus $\log(U_{m+1}/U_m)\le-1/(2m+2)+1/(m(m+1))<0$ for
$m\ge5$. Finally $U_5=7\cdot42(6/10)^{10}<2$.
This proves that \eqref{eq:root} is less than one for $r=2$ and
therefore for every $r$ in the stated range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grass}]
For $p\ge7$, Lemmas~\ref{lem:chern} and~\ref{lem:degree} give
\[
 \frac{N(V,L)}{M(n,p)}
        <\frac{pD_r}{2}\left(\frac{p-1}{n}\right)^n<1 .
\]
For $p=5$ it suffices to consider $V=\Gr(2,5)$. Here $n=6$ and
the bound by $e_2$ gives $35625$, just above $M(6,5)$. We compute
the full top Chern number. If $x,y$ denote the roots of $\cS^*$,
the tautological sequence yields
\[
 c(\Om_{V/k})=\frac{(1-x)^5(1-y)^5}{1-(x-y)^2},\qquad h=x+y .
\]
For a symmetric homogeneous polynomial $Q$ of degree six, integration
on $V$ extracts the coefficient of $x^4y^3$ in $(x-y)Q$. Indeed,
by the two-variable alternant formula this functional selects the
Schur polynomial of shape $(3,3)$, the point class. Applying it to
$\sum_{i=0}^6 (t h)^{6-i}c_i(\Om_{V/k})$ gives
\[
 \int_V c_6(\Om_{V/k}\otimes L^t)
      =5t^6-25t^5+57t^4-75t^3+60t^2-30t+10.
\]
At $t=5$ this gives $N(V,L)=27610<6^6\cdot 5^5/4^6$.
Proposition~\ref{prop:global} proves canonicity. By adjunction in
$\Tot(L)$ we have $\omega_T\simeq\rho^*(\omega_V\otimes L^{p-1})
\simeq\rho^*L^{-1}$. As $\rho$ is finite, $T$ is Fano.
\end{proof}

\begin{example}\label{ex:hess}
Fix $P\in V$ and $h_0\in H^0(V,L)$ with $h_0(P)\ne0$. Take
$a=h_0^p+g$ for general $g\in H^0(V,\cI_P^3\otimes L^p)$.
For $Q\ne P$ choose $l\in H^0(V,L)$ vanishing at $P$ but not at $Q$.
Since $L^{p-3}$ is very ample, $l^3H^0(V,L^{p-3})$ generates all
first jets at $Q$. Singularity of $(a=0)$ at $Q$ imposes $n+1$
independent conditions on $g$, whereas $Q$ varies in dimension $n$.
Thus $(a=0)$ is smooth and misses $P$. Yet $a/h_0^p\in1+\fm_P^3$,
so $P$ is an isolated critical point with zero Hessian. The cover is
canonical by Theorem~\ref{thm:grass} although the critical point is
not admissible in the sense of \cite[Definition~3.7]{Okada}.
\end{example}

\section*{Acknowledgments}
The authors have made substantial use of OpenAI Codex (model \mbox{gpt-6.3-astra})  in this project. The main results
emerged from discussion with AI, during which we supplied the main ideas
and directed the research. We used AI to assess the feasibility of proposed approaches, develop
technical arguments, check proofs and references, and improve the exposition.
We have independently checked the arguments and references, and have substantially revised
the manuscript.

\clearpage
\pagestyle{references}

\end{document}